\documentclass[11pt,a4paper]{article}
\usepackage[margin=29mm,top=28mm,bottom=29mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array,enumitem}

\usepackage{tikz}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Algebraic and automata-theoretic obstructions to survival certificates for 196},pdfauthor={A. M. Silva}}
\newcommand{\chronentry}[1]{\href{https://dailypalindrome.net/chronology/\#note-12-27-#1}{entry~#1}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\setlist{itemsep=2pt,topsep=5pt,leftmargin=*}
\renewcommand{\arraystretch}{1.13}
\title{Algebraic and automata-theoretic obstructions\\[2pt]
to survival certificates for 196}
\author{A. M. Silva}
\date{}

\makeatletter
\renewcommand{\@maketitle}{%
  \begingroup
    \centering
    \setlength{\parskip}{0pt}%
    {\LARGE\@title\par}
    \vspace{12pt}%
    {\normalfont\large\@author\par}
  \endgroup
  \vspace{17pt}%
}
\makeatother
\renewenvironment{abstract}{%
  \par\small
  {\centering\bfseries\abstractname\par}
  \vspace{5pt}%
  \setlength{\leftskip}{2.5em}%
  \setlength{\rightskip}{2.5em}%
  \hyphenpenalty=2500
  \exhyphenpenalty=500
  \tolerance=1400
  \noindent\ignorespaces
}{\par\medskip}

\begin{document}
\maketitle

\begin{abstract}
The reverse-and-add sequence starting at 196 is obtained by repeatedly adding the current term to its decimal reversal. The conjecture that this sequence contains no palindrome can be stated entirely in terms of carries. If an addition has no carries, the symmetry of the column sums gives a palindrome. If a palindrome arises with carries, the next addition is carry-free. Thus the conjecture holds exactly when every addition produces a carry. A proof could use a rule that accepts 196 and guarantees that each accepted input produces a carry and has an accepted successor. This paper studies such rules using matrix product tensors. Each sum of opposite digits selects a matrix that acts on a vector passed from one pair to the next. If a fixed product implements the rule by accepting exactly when its value is nonzero, Hankel minors show that the vector needs at least 30 coordinates. The bound rises to 42 under the stronger rule that an input is accepted if and only if it produces a carry and its successor is accepted. Contracting the tensor with the carry transitions defines a pullback. After \(t\) steps it returns the value of the observable at the \(t\)-th iterate if each step produced a carry, and zero otherwise. Nonzero values at 196 for arbitrarily large \(t\) would prove the conjecture. Such a real matrix product observable with a finite-dimensional span of pullbacks exists exactly when a finite automaton can implement the stronger rule. In the truncated tensor algebra, the ordered product \(\prod_i(1+E_i)\) counts subsequences of carry events \(E_i\). For any fixed order \(k\ge1\) and modulus \(q\ge2\), there is an input that reaches a palindrome and agrees with the fourteenth iterate of 196 on every subsequence count of order at most \(k\) modulo \(q\). The conjecture remains open.
\end{abstract}

\noindent\textbf{Keywords.} Reverse and add, matrix product tensors,
tensor algebras, regular languages, invariant subspaces.

\section{Decimal rows and the propagation problem}

The first three steps of the decimal reverse-and-add process starting
from 196 give \({196+691=887}\), \({887+788=1675}\) and
\({1675+5761=7436}\). Whether this process ever produces a
palindrome remains open \cite{nishiyama}. The second addition illustrates how a carry in the leading column
can change all the digit pairs in the next step. In \(887+788\) the two outer columns have the
same sum \(8+7=15\) before carries, while the middle column has
sum \(8+8=16\). The last carry supplies the leading 1 of 1675.
Without that digit the 5 would pair with 6 and the 7 would
occupy the center. In 1675 the 5 pairs with 1 and the 7 pairs
with 6, giving sums \(1+5=6\) and \(6+7=13\) for the next step.
The second pair therefore produces a carry even though the
outer pair does not.

The connection with palindromes comes from the symmetry of these
sums. If every sum is less than ten, no carry occurs and the sums
themselves are the digits of a palindrome. A palindrome can also
arise with carries, as in \(29+92=121\). In this case the next
addition, \(121+121=242\), has no carries. Lemma~\ref{obs:criterion}
proves that the same conclusion holds whenever an addition with
carries produces a palindrome. It therefore suffices to find a set
of integers containing 196 such that every member produces a carry
and the result of the addition belongs to the same set.

Two constructions measure how much information
about digit order is needed to recognize such a set. The first
assigns a matrix to each sum and multiplies the matrices in the
order in which the pairs occur, starting at the ends. For 1675 the
first two factors are \(M_6 M_{13}\). The dimension of the vector
passed between factors measures how much information the product
can retain about earlier pairs. The second construction records
the sums together with the carries and counts how often a given
sequence of these events occurs, allowing gaps. Its order is the
largest number of events counted together. The obstructions arise when a rearrangement preserves the
information used by the rule but leads to a palindrome.

\paragraph{Relation to the research chronology.}
This paper and the research chronology of \emph{The Daily Palindrome}~\cite{daily}
are part of the same project. The entries of 27 December 2026
report several of the obstructions for which we give proofs and
the data needed to check the finite comparisons. Results beyond
those entries include the characterization by finite automata in
Theorem~\ref{obs:equivalence} and the twelve-input identity used to
prove Proposition~\ref{obs:dual}. In Theorem~\ref{obs:mod} we also
use the insertion at time 14 to exclude arbitrary tests on the
residues of subsequence counts of bounded order, for every modulus
\(q\ge2\).

The reverse and add map is \(T(n)=n+\operatorname{rev}_{10}(n)\) for
positive integers \(n\).  Write \(a_0,\ldots,a_{L-1}\) for the digits
of \(n\), starting at the units, and put \(p_i=a_i+a_{L-1-i}\).
Since the row \(p\) is symmetric, it suffices to record the folded word
\[
 w=(s_0,\ldots,s_{m-1},e),\qquad
 m=\lfloor L/2\rfloor,\qquad s_i=p_i .
\]
The end symbol \(e\) is 19 for even width and \(20+a_m\) for odd width.
Thus \(w(196)=(7,29)\).  Each ordinary sum belongs to
\(\{0,\ldots,18\}\), and \(s_0>0\) if \(m>0\).  With no ordinary pair,
the end must be in \(\{21,\ldots,29\}\).  These conditions characterize
legal words.  Assigning \(\lceil s_i/2\rceil\) to the more significant
digit of each pair and \(\lfloor s_i/2\rfloor\) to the other realizes
the word by a positive integer.

Set \(c_0=0\) and compute digits \(y_i\) and carries \(c_{i+1}\) by
\begin{equation}\label{obs:carry}
 p_i+c_i=y_i+10c_{i+1},\qquad 0\le y_i\le9,\qquad c_{i+1}\in\{0,1\}.
\end{equation}
If \(c_L=1\), append the leading digit \(y_L=1\).  The resulting number
is \(T(n)\), so folding its digits defines a map \(F\) on legal words
independent of the chosen realization. A \emph{stay} preserves the
width (\(c_L=0\)). A \emph{growth} adds one digit (\(c_L=1\)).

\begin{definition}
An input is \emph{free} if \(p_i<10\) for every \(i\), including the
doubled central digit when present.  Let \(\tau(w)\) be the least
\(j\ge0\) for which \(F^jw\) is free, or \(\infty\) if no such \(j\)
exists.  Put \(S_h=\{w:\tau(w)\ge h\}\).
\end{definition}

The one-step characterization of palindromic outputs by opposite
digit sums appears in \cite{ando}. The proof below uses it to
relate the occurrence of a palindrome to the first carry-free input.

\begin{lemma}\label{obs:criterion}
No positive iterate of \(n\) is a palindrome if and only if
\({\tau(w(n))=\infty}\).
\end{lemma}
\begin{proof}
A free input gives the symmetric digit string \(p\) without carries.
Conversely, suppose the output is a palindrome.  On a stay,
\(c_0=c_L=0\).  If \(c_i=c_{L-i}=0\), equality of the opposite
output digits and \eqref{obs:carry} imply
\(10c_{i+1}+c_{L-1-i}=0\).  Induction gives a free input.

On a growth, \(y_0=1\) matches the new leading digit.
The only possible outer sums are 1 and 11. The high column
overflows, so \(p_0=11\). For \(1\le i<L\) suppose
\(p_{i-1}=11\delta\) with \(\delta\in\{0,1\}\).
Then \(c_i=\delta\), and the opposite input column gives
\(y_{L-i}=\delta+c_{L-i}\).  Since \(y_i=y_{L-i}\),
\[
 p_i=c_{L-i}+10c_{i+1}.
\]
If \(c_{i+1}=0\), the opposite column has sum at most 1, so
its outgoing carry is zero. If \(c_{i+1}=1\), its sum is at least
10 and the outgoing carry is one. Thus \(c_{L-i}=c_{i+1}\) and
\(p_i=11c_{i+1}\). This proves inductively that all
input sums belong to \(\{0,11\}\).  Every output digit is at most two,
so the output itself is a free input for the next addition.
\end{proof}

\begin{definition}\label{obs:certificate}
A survival certificate through 196 is a sequence of predicates \(J_t\)
on legal words satisfying
\begin{equation}\label{obs:propagate}
 J_0(7,29),\qquad
 J_t(w)\ \Longrightarrow\ w\in S_1\ \text{and}\ J_{t+1}(Fw).
\end{equation}
A representation on \(S_h\) must agree with \(J_t\) for every word
in \(S_h\). Outside this set its values are unrestricted, but the
predicates themselves still satisfy \eqref{obs:propagate} on all
legal words.
\end{definition}

Write \(w_t=F^t(7,29)\).  By induction each \(w_t\) must be accepted,
and any word with finite \(\tau\) must be rejected at every time.
Such a word serves as a control for a representation on \(S_h\)
only when its delay \(\tau\) is at least \(h\).

A linear representation of a scalar observable consists of a row
\(\ell\), a square matrix \(M_s\) for each ordinary sum, and a column
\(b_e\) for each end symbol, all of the same dimension over a field.
The matrices act in order from the exterior inward,
\begin{equation}\label{obs:matrix}
 f(w)=\ell M_{s_0}\cdots M_{s_{m-1}} b_e .
\end{equation}
When the argument is an integer \(n\), the notation \(f(n)\)
means \(f(w(n))\). For an ordinary word \(R\), write \(M_R\) for the product in
written order, with the empty product equal to the identity.
For fixed \(m\), the values in \eqref{obs:matrix} form a
\emph{matrix product tensor} with local entries
\(A_{\alpha s\beta}=(M_s)_{\alpha\beta}\). The same local tensor
is used at every position and every width. At a cut \(w=uve\)
between ordinary sums the contraction factors as
\[
 f(uve)=\sum_{\alpha=1}^{d}
       (\ell M_u)_\alpha (M_v b_e)_\alpha .
\]
The shared index has \(d\) possible values. This is the
\emph{bond dimension} of the representation. For instance, at
\(1675\) the cut between the sums 6 and 13 separates
\(\ell M_6\) from \(M_{13}b_{19}\).

In the language of weighted automata, \eqref{obs:matrix} represents
a recognizable series \cite[Chapters 1 and 2]{berstel}.
For the relation between weighted automata and matrix product
representations see \cite{crosswhite}. A test by nonvanishing
must give zero on every control in its domain. A test by strict
positivity over the reals can also reject a control by assigning
it a negative value. The rank argument in Section~\ref{obs:minor}
uses the forced zeros.

\section{Finite temporal span and regular languages}\label{obs:regular}

For a fixed set \(J\) and a real observable \(f\) on legal words, put
\[
 c(w)=[w\in S_1],\qquad
 B(J)=\{w:c(w)=1,\ Fw\in J\},\qquad
 (\mathcal L f)(w)=c(w)f(Fw).
\]
Here \(c(w)\) tests whether any carry occurs, whereas \(c_i\) in
\eqref{obs:carry} is a single carry bit. The factor \(c(w)\) kills
the evolution at the first free input. Forward propagation of a fixed
predicate means \(J\subseteq B(J)\). Equality also admits every
nonfree predecessor of a member of \(J\). The inclusion is the
inductive invariant condition used in regular model checking
\cite{esparza}. Here a step can increase the width, so the
length-preserving hypothesis of that model does not apply. The
construction below accounts for the new leading digit explicitly.

Call \(f\) \emph{recognizable} if it has a fixed representation
\eqref{obs:matrix} over the reals. Its spatial dimension is the
bond dimension of that representation. Its \emph{temporal span}
is the span of the functions \(\mathcal L^j f\) for \(j\ge0\).
The distinction follows from
\[
  (\mathcal L^j f)(w)=[\tau(w)\ge j]\,f(F^j w).
\]
The bond dimension counts coordinates along one word, while the
temporal span measures how many independent functions arise under
iteration. A regular language is a set recognized by a finite
automaton on the folded words, including the end.

For example, a finite automaton can test for a carry by keeping
one bit that records whether it has seen a sum of at least ten.
It accepts \(w_0\), but it also accepts the row of \(29\), whose
successor \(121\) is free. To certify survival the decision must
propagate to the next input.

Figure~\ref{fig:connections} relates the three descriptions used below.
The entries of a real matrix product can take infinitely many values.
To construct a finite automaton it suffices to preserve a transfer
identity and one nonzero value. In the following theorem,
persistence means nonvanishing at the initial row for arbitrarily
late pullbacks.

\begin{theorem}\label{obs:equivalence}
The following existence statements are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item A recognizable \(f\) has finite temporal span and
\((\mathcal L^j f)(w_0)\ne0\) for arbitrarily large \(j\).
\item A regular language \(J\) of legal words satisfies
\(w_0\in J=B(J)\).
\item A recognizable \(g\) satisfies \(\mathcal Lg=g\) and \(g(w_0)\ne0\).
\end{enumerate}
\end{theorem}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.87pt,y=-.87pt,
    every node/.style={font=\sffamily\small,align=center,inner sep=0pt},
    field/.style={draw=#1,fill=#1!10,rounded corners=5pt,line width=.85pt}]
  \definecolor{algebra}{HTML}{525252}
  \definecolor{tensor}{HTML}{525252}
  \definecolor{automata}{HTML}{525252}
  \path[draw=black!48,fill=black!2,line width=.95pt]
    (170,40) -- (65,165) -- (275,165) -- cycle;
  \path[field=algebra] (99,5) rectangle (241,58);
  \path[field=tensor] (3,145) rectangle (128,199);
  \path[field=automata] (212,145) rectangle (337,199);
  \node at (170,31.5) {Noncommutative\\algebra};
  \node at (65.5,172) {Tensor\\complexity};
  \node at (274.5,172) {Automata and\\formal languages};
  \node[font=\sffamily\small\bfseries] at (170,116) {Arithmetic\\dynamics};
\end{tikzpicture}
\caption{The order of the matrix factors records the order of the
digit sums. Hankel minors bound the bond dimension. On a finite
temporal span, a transfer identity yields the automaton in
Theorem~\ref{obs:equivalence}.}
\label{fig:connections}
\end{figure}

\begin{proof}
First, \(\mathcal L\) preserves recognizability. Scan the two ends
of the addition toward the middle, guessing \(c_L\) once and
keeping the two bits \(c_i,c_{L-i}\) at the current cut. Compute the
low output digit and guess \(c_{L-1-i}\), checking the high column
in \eqref{obs:carry}. On a stay, emit the sum of the two new digits.
On a growth, add the low digit to the pending high digit, initially
1, and save the new high digit. At the end, check that the bits
meet, using the central column if present, and fold the remaining
digits. The remaining list has length at most two. Keep a flag for
a sum of at least ten, including the center, and reject if none occurs.
Every nonfree legal word has exactly one successful path, since
the ordinary carries are unique.

To write the contraction explicitly, let \(C_{s,q}(a,b)\) count
the transitions from carry state \(a\) to carry state \(b\) that
read \(s\) and emit \(q\). The state includes the branch, the
pending digit when needed and the flag just described. The local
matrix for the pullback is
\begin{equation}\label{obs:contraction}
 \widetilde M_s=\sum_{q=0}^{18} C_{s,q}\otimes M_q,\qquad
 (\widetilde M_s)_{(a,\alpha),(b,\beta)}
   =\sum_{q=0}^{18} C_{s,q}(a,b)A_{\alpha q\beta}.
\end{equation}
Thus the output sum of the addition is the input index of the
observable. At the left boundary use \(\ell\) in each admissible
initial state and zero elsewhere. At the right boundary, if a
successful completion on \(e\) emits a final ordinary word \(R\)
and end \(e'\), add \(M_R b_{e'}\) to the corresponding block of
\(\widetilde b_e\). If the completion emits only an end symbol, its
contribution is \(b_{e'}\). Contraction sums
over carry paths, giving \(f(Fw)\) on the unique successful path
and zero on free inputs. Hence \(\mathcal L f\) is recognizable.
Direct sums realize linear combinations.

Assume (i), let \(U\) be the temporal span and put \(d=\dim U\).
The descending sequence \(\mathcal L^j U\) stabilizes by step \(d\).
On \(W=\mathcal L^d U\) the operator is surjective and hence
invertible. By (i) there is a \(j\ge d\) for which
\((\mathcal L^j f)(w_0)\ne0\), and \(\mathcal L^j f\in W\). Writing
a basis of \(W\) as a column \(\Phi\) of recognizable functions gives
an invertible matrix \(M\) with
\begin{equation}\label{obs:invertible}
 M\Phi(w)=c(w)\Phi(Fw)
\end{equation}
on every legal word.

Choose a nonzero coordinate \(\alpha\) of \(\Phi(w_0)\). Let
\(R\subseteq\mathbb R\) be the ring generated over \(\mathbb Z\)
by the entries of the linear representations of the basis functions,
the entries of \(M\) and \(M^{-1}\), and \(\alpha^{-1}\).
All evaluations of \(\Phi\) belong to \(R\) coordinatewise.
For any maximal ideal \(\mathfrak m\) of \(R\), the field
\(R/\mathfrak m\) is finitely generated as a ring and is therefore
finite by \cite[Lemma~3.2(iii)]{nica}. Reduce the matrices and
boundary vectors modulo \(\mathfrak m\).

The coordinate \(\alpha\) and matrix \(M\) remain invertible
because their inverses reduce with them.
Equation~\eqref{obs:invertible} survives at every word because each
evaluation uses only sums and products. Over the finite field an
automaton can store all current row vectors for the basis functions
and accept a legal word when its reduced column is nonzero.
Writing \(\overline{\Phi}\) for that column, \eqref{obs:invertible}
gives
\[
 \overline{\Phi}(w)\ne0
 \quad\Longleftrightarrow\quad
 c(w)=1\ \text{and}\ \overline{\Phi}(Fw)\ne0.
\]
Since the selected coordinate at \(w_0\) survives, the accepted
language satisfies (ii). The reduction can change the
support away from \(w_0\). The proof requires no regularity assumption
on the support of the original real series.

For (ii) to (iii) take \(g=1_J\), using the transition matrices of
a deterministic automaton for \(J\). Its indicator is fixed because
\(J=B(J)\). Finally (iii) gives (i) with temporal dimension one.
\end{proof}

In particular, a recognizable eigenfunction with nonzero eigenvalue
and nonzero value at \(w_0\) gives (i). Conversely, under (ii) one can
take a nonnegative eigenfunction with eigenvalue one. Even exponential
rank growth for a representation of the full iterated relation leaves
this possibility open, since the indicator records only membership in
one language.

\section{Spatial dimension on raw digit sums}\label{obs:minor}

A temporal eigenfunction has a one-dimensional temporal span.
Its matrix product along a word must still distinguish many different
prefixes. The bounds of 30 and 42 reported in \cite[\chronentry{11}]{daily}
follow from finite submatrices of the
Hankel matrix, indexed by prefixes and suffixes, as in the rank
method for recognizable series \cite[Chapter 2]{berstel}. Under equality, words that reach the same orbit row
after different numbers of additions furnish additional prefixes
that the representation must distinguish.

\begin{theorem}\label{obs:minor-bound}
Over any field let \(X\) have a fixed representation
\eqref{obs:matrix} of dimension \(d\), allowing a matrix \(b_e\)
for vector output. Put \(J=\{w:X(w)\ne0\}\) on the legal words and
suppose \(w_0\in J\). Then
\[
 J\subseteq B(J)\ \Longrightarrow\ d\ge30,\qquad
 J=B(J)\ \Longrightarrow\ d\ge42 .
\]
The second bound applies to a common spatial representation of the
coordinates in \eqref{obs:invertible}.
\end{theorem}

\begin{proof}
Cut each word in Appendix~\ref{app:cuts} as \(u_i v_i\), with
the end in \(v_i\). Each diagonal word belongs to \(J\) under
the corresponding hypothesis. The order ensures that each crossed word
\(u_i v_j\) has finite delay for \(i<j\). For each \(j\) choose an output coordinate
\(\rho_j\) nonzero on \(X(u_jv_j)\). Then
\[
 H_{ij}=\rho_j\bigl(X(u_i v_j)\bigr)
\]
is lower triangular with nonzero diagonal. It factors through the
\(d\) coordinates of the prefix rows \(\ell M_{u_i}\), so \(d\)
is at least the list length. All crossings are legal because the
prefixes are nonempty with positive first sum.

The first list cuts 30 orbit words, allowing different cuts of the
same word. These words must be accepted by forward propagation.
For the second list, suppose \(z\) reaches an orbit word \(w_t\)
after \(h\) additions through nonfree inputs. Under equality,
\(h\) backward applications of \(B(J)=J\) give \(z\in J\).
Admitting these predecessors gives 42 cuts.

Appendix~\ref{app:cuts} specifies the cuts and the finite checks.
The numbers of crossings and the largest delays are
\[
\begin{array}{lrr}
\toprule
\text{List}&\text{Crossings}&\max\tau\\
\midrule
\text{Forward}&435&47\\
\text{With predecessors}&861&46\\
\bottomrule
\end{array}
\]
For example, crossing the first prefix and second suffix in the
longer list gives \((1,9,8,12,24)\). This is the word of 154646440,
which reaches the free input 1262343361 after four additions.
\end{proof}

For a scalar eigenfunction with eigenvalue \(\lambda\ne0\) the
diagonal entries of the second minor are
\(\lambda^{t-h}X(w_0)\). Its determinant is therefore
\(\lambda^{452}X(w_0)^{42}\). The bounds concern matrices reading
the raw sums. Supplying the carries at each position changes the
alphabet, and a test by strict positivity allows negative values
above the diagonal.

\section{Carry events and signed scores}\label{obs:events}

At pair \(i\), the complete event records the sum together with
the carries and the pending digit of the folded addition,
\[
 E_i=([i=0],g,c_i,c_{L-i},h_i,s_i,c_{L-1-i}),\qquad
 g=c_L,\qquad
 h_i=\begin{cases}0&g=0,\\ y_{L-i}&g=1.\end{cases}
\]
At \(i=m\) the last two fields are instead \((e,2)\). This includes
the terminal event even at width one. Write \(E(w)\) for the
resulting word. To retain its order, take the free abelian group
\(V\) with one basis vector for each event and form the truncated
tensor algebra
\[
  T_{\le k}(V)=\bigoplus_{j=0}^k V^{\otimes j}.
\]
Products concatenate tensors and discard terms of degree above
\(k\). Identifying each event with its basis vector, define
\begin{equation}\label{obs:signature}
 \Sigma_k(a_1\cdots a_r)=\prod_{i=1}^r(1+a_i)
       \quad\text{in }T_{\le k}(V).
\end{equation}
In degree \(j\), choosing the nonconstant term at positions
\(i_1<\cdots<i_j\) contributes
\(a_{i_1}\otimes\cdots\otimes a_{i_j}\). Thus the coefficient
\(N_u(w)\) of \(u\) in \(\Sigma_k(E(w))\) counts subsequences
spelling \(u\), with gaps allowed. For example, \(XYX\) and
\(XXY\) have the same degree-one part, but the coefficient of
\(X\otimes Y\) is one in the first word and two in the second.

Write \(\pi_k=(N_u)_{1\le |u|\le k}\) and \(\phi=\pi_1\).
Equality of \(\pi_k\) is \(k\)-binomial equivalence of the event
words \cite{lejeune}. For integer arguments, \(\phi(n)\) denotes
\(\phi(w(n))\), and likewise for \(\tau\).

\subsection{A twelve-input identity}

A three-input test restricts the signed score \(H=v\cdot\phi\)
to rows for which the first three additions all produce carries.
The proposed transfer inequalities are
\begin{equation}\label{obs:maskedrule}
 H(196)>0,\qquad H(n)\le0\quad(\tau(n)=3),\qquad
 H(n)\le H(Tn)\quad(\tau(n)\ge4).
\end{equation}
A positive score on \(S_3\) would imply delay at least four.
The successor would then lie in \(S_3\) and have positive score.
Since \(w_0\in S_3\), this would give a certificate through 196.
The inequalities place no restriction on the three shorter delays.

\begin{proposition}\label{obs:dual}
No assignment of real weights to the complete event alphabet
satisfies \eqref{obs:maskedrule}.
\end{proposition}
\begin{proof}
For \(\tau(n)\ge3\) set
\(d(n)=\phi(n)-[\tau(n)\ge4]\phi(Tn)\). Take
\[
\begin{aligned}
 C&=\{196,887,1675,7436,4983,8877,14940,16851,32712,54435\},\\
 D&=\{16665,28772\}.
\end{aligned}
\]
Direct addition gives \(\tau\ge4\) on \(C\) and \(\tau=3\) on
\(D\). Their contributions satisfy the vector identity
\begin{equation}\label{obs:dualidentity}
 \sum_{n\in C\cup D}d(n)=2\phi(196).
\end{equation}
After cancelling successive terms from the four chains starting at
\(196,4983,14940,16851\), it suffices to check that the event
histograms in the two halves of the following table have equal
totals. Each of these eight additions is a stay, so omit \(g,h_i\),
both zero. In the remaining five fields put
\[
\begin{array}{lll}
 A_s=(1,0,0,s,1),&P=(1,0,0,1,0),&Q=(0,0,0,8,1),\\
 D_s=(0,0,1,s,1),&R_s=(0,1,1,s,2),&Z=(0,0,1,29,2).
\end{array}
\]
\[
\begin{array}{rl@{\qquad}rl}
\toprule
 n& E(w(n))& n&E(w(n))\\
\midrule
 4983&A_7,D_{17},R_{19}&196&A_7,Z\\
 14940&P,Q,Z&13783&A_4,D_{11},R_{27}\\
 16851&A_2,D_{11},R_{28}&19881&A_2,D_{17},R_{28}\\
 28772&A_4,D_{15},R_{27}&107880&P,Q,D_{15},R_{19}\\
\bottomrule
\end{array}
\]
Every event occurs once on either side. The growth
events of 7436 occur with opposite signs in the comparisons at
1675 and 7436, so no weight assigned to those events can change
the identity. Each \(v\cdot d(n)\) in the sum is nonpositive by
\eqref{obs:maskedrule}. Taking the scalar product of
\eqref{obs:dualidentity} with \(v\) gives \(2H(196)\le0\).
\end{proof}

Even without the transfer inequalities, the full histogram cannot
determine acceptance on \(S_{12}\). For the exchange at time 19
recorded in \cite[\chronentry{2}]{daily}, compare
\(T^{19}(196)=16403234045\) with \(35232223253\). Their ordinary
sums are \(6,10,4,4,6\) and \(6,10,4,6,4\), with end 22.
The last two ordinary events are interchanged, since both are loops at
\((g,c_i,c_{L-i},h_i)=(0,0,0,0)\). Every other record agrees.
The second word has delay 12 by \eqref{obs:carry}, whereas the first
must be accepted.

\subsection{Two opposite preferences for the same ordered pair}

The exchanges at times 30 and 95 force opposite preferences for
the same pair of events \cite[\chronentry{9}]{daily}. The second
comparison uses three earlier substitutions that preserve the counts
of single events and ordered pairs.

\begin{theorem}\label{obs:threshold}
No certificate \eqref{obs:propagate} agrees on \(S_{10}\) with the
strict positivity test for
\[
 H_t(w)=b_t(\phi(w))+\sum_{P,Q} c_{PQ}N_{PQ}(w)
\]
when the pair coefficients are fixed real numbers. The functions
\(b_t\) are arbitrary.
\end{theorem}
\begin{proof}
Let \(X=(0,0,0,0,0,1,0)\) and \(Y=(0,0,0,0,0,3,0)\).
Interchanging consecutive events \(XY\) to \(YX\) changes the
two counts by \(-1,+1\) and leaves the rest unchanged, since every
other position precedes both events or follows both. At time 30
the word \((4,4,1,3,6,9,10,6,19)\) has \(XY\) at indices \(2,3\).
Switching them gives the row of \(2221355335430122\), of delay 10.
Thus \(c_{XY}-c_{YX}>0\).

Continue from the original orbit, making the following substitutions
immediately before the indicated additions. In each line, starting
at each of the two indices, reverse the adjacent pair of raw sums.
Indices start at zero.
\[
\begin{array}{rcccr}
\toprule
 t&\text{Indices}&\text{First pair}&\text{Second pair}&
   \text{End}\\
\midrule
40&5,7&9,6&6,9&19\\
83&6,8&4,8&8,4&19\\
86&9,14&12,10&10,12&24\\
\bottomrule
\end{array}
\]
At each substitution compute \(E\) by \eqref{obs:carry}
before and after reversing the two pairs. The four affected events
are \(P,Q,Q,P\) in the indicated positions before and \(Q,P,P,Q\)
after, and the other events agree. The two changes in pair counts
cancel. For each substitute, applying the same recurrence confirms
that inputs 0 through 9 relative to the substitution are nonfree.
Thus the substitute lies in \(S_{10}\). The incoming word is accepted
by induction, hence also lies in \(S_{10}\). Since their scores agree,
the substitute is accepted. Continue from that word at each step.

The resulting accepted word at time 95 has end 19 and ordinary part
\[
 (1,3,5,10,12,11,7,4,7,12,9,4,6,5,3,1,1,7,9,8,10,9,8).
\]
At indices \(14,15\) the events are \(YX\). Reversing these two gives
a word of delay 18. This forces \(c_{XY}-c_{YX}<0\), a contradiction.
\end{proof}

The same reasoning applies to a nonnegative threshold. The second
comparison uses a word forced by propagation through equal signatures.
It need not occur on the orbit of 196. A general function of the
integer counts \(\pi_2\) could change its preference between the
two contexts, so the theorem leaves that case open.

\section{An obstruction at every finite order}\label{obs:modular}

The chronology \cite[\chronentry{5}]{daily} records the repeated
event at time 14 and the resulting obstruction to polynomial tests.
Writing each subsequence count as a function of the number of
insertions also lets us treat arbitrary decisions based on the
residues of these counts modulo a fixed integer.

\begin{lemma}\label{obs:loop}
The words
\[
 z_n=(4,5^n,4,13,9,27)
\]
use \(5^n\) to denote \(n\) copies of 5. Then \(z_0=w_{14}\),
\(E(z_n)=U P^n V\) with \(UV=E(z_0)\) and
\(P=(0,0,0,0,0,5,0)\), and \(\tau(z_n)=14\) for all \(n\ge9\).
\end{lemma}
\begin{proof}
The integer at time 14 is \(227574622\). At the cut after the first
ordinary sum, the two carries are zero on a stay. Hence each inserted
5 has event \(P\) and preserves the remaining events.

Direct use of \eqref{obs:carry} gives delay 14 for \(n=9,10\).
For \(z_{11}\), consider the cut before pair 9 at each of the first
fourteen additions. Appendix~\ref{app:carry} gives the common
carry \(a=c_9=c_{L-9}\), the pending digit \(h=h_9\) and the sum
\(s\) to insert at the cut. At every step
\(\lfloor(s+a)/10\rfloor=a\). On growth,
\((s+a)\bmod10=h\), so the pending digit is also preserved.
Consequently one extra pair leaves the two carries and any pending
digit unchanged and emits \(2((s+a)\bmod10)\). This is the next
listed \(s\), ending with 2 at time 14. Repeating the insertion
therefore adds the same number of pairs at the same cut in each
successive row. All original high sums persist until the last row,
whose original maximum is 9 and whose new sums are 2.
\end{proof}

\begin{theorem}\label{obs:mod}
For every \(k\ge1\) and \(q\ge2\), no decision based on
\(\pi_k\bmod q\) at time 14 can represent a certificate on \(S_{14}\).
A test for nonvanishing of a finite vector of real polynomials in
\(\pi_k\) is also impossible there.
\end{theorem}
\begin{proof}
The repeated event contributes the factor \((1+P)^n\) to the
ordered product \eqref{obs:signature}. Lemma~\ref{obs:loop} therefore
gives
\[
 \Sigma_k(E(z_n))=
 \Sigma_k(U)\left(\sum_{i=0}^{k}\binom ni P^i\right)\Sigma_k(V).
\]
Take \(n\ge\max(9,k)\) divisible by
\(q\operatorname{lcm}(1,\ldots,k)\). Every coefficient
\(\binom ni=(n/i)\binom{n-1}{i-1}\) for \(1\le i\le k\)
is divisible by \(q\). The residues agree with those of \(z_0\),
yet \(z_n\) must be rejected. For the second assertion each coordinate
is a polynomial in \(n\) that must vanish for all \(n\ge9\).
It must vanish at zero as well, contradicting acceptance of \(w_{14}\).
\end{proof}

The modular result allows arbitrary decisions on the residues. It
does not give equality of integer signatures, since the total of the
single-event counts already detects the inserted length. For a
nonvanishing matrix test the same family requires \(u v\ne0\) and
\(u M_P^n v=0\) for \(n\ge9\), where the two boundaries absorb the
fixed context. An invertible \(M_P\) would extend the zero sequence
backward by its characteristic recurrence. The next family gives
more information about the required singular action.

\section{A binary family at the thirteenth addition}

For matrices on raw sums, an earlier orbit row admits two types of
insertion at the same cut.
The integer \(T^{13}(196)=111589511\) gives
\(w_{13}=(2,2,6,14,28)\).  In this section \(A\) denotes the letter
2 and \(B\) the letter 1.  Put \(U=(2)\), \(V=(6,14,28)\), so that
\(w_{13}=UAV\), with juxtaposition denoting concatenation.  Both
letters can be inserted after \(U\) without changing the exterior
carries, since the two incoming carries at that cut are zero.

For every nonempty concatenation \(R\) of the blocks \(A,BA,BBA\),
the word \(URAV\) has delay six \cite[\chronentry{10}]{daily}.
The following criterion determines exactly which words \(W\) give
the same delay for \(UWAAV\).

\begin{theorem}\label{obs:binary}
For every word \(W\) in \(A,B\), including the empty word,
\[
 \tau(UWAAV)=6
 \quad\Longleftrightarrow\quad
 W\text{ contains no consecutive }BBB .
\]
If \(BBB\) occurs, the delay is greater than six.  Consequently for
\(\Gamma=\{A,BA,BBA\}\) and every nonempty concatenation
\(R\in\Gamma^+\), the word \(URAV\) has delay six.
\end{theorem}

\begin{proof}
Write \(w=(w_1,\ldots,w_r)\) for the sums in \(W\), and \(kw\)
for entrywise multiplication by \(k\).  With brackets denoting
indicators, let
\[
 b_i=[w_i=1],\quad b_0=b_{r+1}=0,\qquad
 d_i=b_{i-1}+b_i,\quad e_i=10+2d_i-[i=1]
\]
where \(d_i,e_i\) run from \(i=1\) to \(r+1\).  The following table
gives the complete folded calculation.  Its last column records the
actual central sum in place of the end symbol.
\[
\begin{array}{clc}
\toprule
 j&\text{Ordinary sums after }j\text{ additions}&\text{Center}\\
\midrule
 0&2,w,2,2,6,14&16\\
 1&4,2w,4,4,13,9&14\\
 2&8,4w,8,9,7,0&10\\
 3&16,8w,16,18,14,1&0\\
 4&7,(14+d_i)_{i=1}^{r+1},16,14,6,1&\varnothing\\
 5&15,(e_i)_{i=1}^{r+1},14,9,13,2&\varnothing\\
 6&6,e_1-3,(e_{i-1}+e_i-18)_{i=2}^{r+1},e_{r+1}-4,5,4,6&4\\
\bottomrule
\end{array}
\]
The first three additions are stays.  In particular the 4 adjacent
to 13 at step one becomes 9 because the carry from 13 enters its
high column.  On the growth at step three, each adjacent pair \(s,t\)
in \(16,8w,16\) contributes
\[
 (s\bmod 10)+[t\ge10]+(t\bmod 10)+[s\ge10].
\]
Indeed, the extra leading digit shifts the high partner by one column.
In this part of the row, 16 always generates a carry and 8 never
does.  The contributions per entry are thus 7 and 8, respectively,
giving \(14+d_i\).

On the next stay, each of these sums receives two incoming ones except
at the first low column, which follows 7.  This gives \(e_i\).
At the final growth \(e_1\) can be 9, in which case it passes the
carry from 15 on the low side and a one on the high side.  All other
\(e_i\) are at least 10.  The internal folded sums are therefore
\(e_{i-1}+e_i-18\), with the two boundary sums displayed in the table.
When \(r=0\) the internal list is empty.

Every row before step six has a sum at least 10.  The only possible
such entries at step six are
\[
 2+2(b_{i-2}+2b_{i-1}+b_i)-[i=2],\qquad 2\le i\le r+1 .
\]
They attain 10 precisely at a triple of consecutive ones.
Finally, cutting after each \(A\) factors \(WA\) into blocks of
\(\Gamma\) exactly when \(W\) avoids \(BBB\).
\end{proof}

Deleting the second 2 from \(w_{13}\) also gives delay six.  A
realization of \(UV\) is 1378731, and the successive maximum input
sums through the free row are \(16,14,10,18,14,11,9\).

\begin{corollary}\label{obs:monoid}
Let a deterministic finite reader specify \(J_{13}\) on \(S_6\),
and let \(q\) be its state after \(U\).  Then
\(q\notin q\cdot\Gamma^+\).  This remains necessary if the final
decision also uses a product in any finite group.
\end{corollary}
\begin{proof}
If \(q\cdot R=q\) for \(R\in\Gamma^+\), use \(R^m\) with \(m\)
the order of the group image of \(R\), taking \(m=1\) without that
factor.  Appending \(AV\) would give identical decisions on \(UAV\)
and \(UR^mAV\), contrary to Theorem~\ref{obs:binary}.
\end{proof}

For example, write \(a,b\) for the state maps of \(A,B\) acting on
the right.  Since \(q\) is in the image of \(a\), the identity
\(aba=a\) would give \(q\cdot BA=q\).  This excludes a counter in
which 2 adds one up to an upper bound and 1 subtracts one down to
zero.  The bound is arbitrary, as are the actions of all other sums.

\section{From invariant products to invariant letters}

For the product \eqref{obs:matrix} at time 13, let \(E\) be its
finite-dimensional column space.  Now use \(A=M_2,\ B=M_1\) for
the actions of the two letters and put
\[
 u=\ell A,\qquad v=M_6M_{14}b_{28},\qquad x=Av,\qquad d=A^2v .
\]
For acceptance by nonvanishing on \(S_6\), Theorem~\ref{obs:binary}
and the deletion give the necessary equations
\begin{equation}\label{obs:local}
 ux\ne0,\qquad uv=0,\qquad
 uM_Wd=0\quad\text{for binary }W\text{ avoiding }BBB .
\end{equation}
In particular \(\ell A^2v\ne0\) and \(\ell A^kv=0\) for all
\(k\ge3\).  On the cyclic space \(Z=\operatorname{span}\{A^iv:i\ge0\}\)
this makes \(A^3Z\) a proper subspace of \(A^2Z\).  Rank and nullity
on \(Z\) imply \(\ker A^2\subsetneq\ker A^3\) on \(E\).  The matrix
of 2 must therefore have a nilpotent chain of length at least three.

To use the mixed words as well, set
\[
 H=\operatorname{span}\{M_R x:R\in\Gamma^+\},\qquad
 K=H+\langle x\rangle,\qquad D=AK .
\]
Then \(H\subseteq\ker u\) and \(x\notin H\).  Each of \(A,BA,B^2A\)
sends \(K\) into \(H\), so all three induce zero on the
one-dimensional quotient \(K/H\).  It takes a further argument to
decide whether \(B\) itself preserves \(H\). The chronology
\cite[\chronentry{10}]{daily} gives joint invariance when
\(\dim\ker A\le2\). The dimension formula below also gives a
criterion for invariance when the nullity is larger.

\begin{theorem}\label{obs:joint}
Assume \eqref{obs:local}.  For \(j\ge0\) put
\(D_j=\sum_{i=0}^j B^iD\), and for \(j\ge1\) let
\(r_j=\dim D_j-\dim D_{j-1}\).  Then
\[
 H=D_2,\qquad \dim(K\cap\ker A)=1+r_1+r_2.
\]
The increments \(r_j\) are nonincreasing, and \(BH\subseteq H\)
holds exactly when \(r_3=0\).  In particular, if
\(\dim\ker A\le2\), the space \(H\) is invariant under both \(A,B\).
If invariance fails, \(\dim E\ge5\).
\end{theorem}

\begin{proof}
Remove the leftmost block of a nonempty product over \(\Gamma\).
The remaining products applied to \(x\) span \(K\), since the empty
product is now allowed.  Hence
\[
 H=AK+BAK+B^2AK=D+BD+B^2D .
\]
As \(AK=D\) and \(\dim K=\dim H+1\), rank and nullity give the
identity.  The map induced by \(B\) from \(D_j/D_{j-1}\) onto
\(D_{j+1}/D_j\) is surjective.  This proves the monotonicity of the
increments, and \(H+BH=D_3\) gives the criterion.  Failure requires
\(r_1,r_2,r_3\ge1\), forcing nullity at least three.  It also requires
\(D\ne0\), hence \(\dim H\ge3\).  The vectors \(x,v\) add two
dimensions to \(H\), since \(x\notin H\) and \(v\in K\) would imply
\(x=Av\in H\).
\end{proof}

\begin{corollary}\label{obs:quotient}
Suppose \(ux\ne0,\ uv=0\) and \(\dim\ker A\le2\).  Let \(L\) be the
smallest subspace containing \(d\) and invariant under \(A,B\).
The remaining equations in \eqref{obs:local} hold if and only if
\(L\subseteq\ker u\).  On the quotient \(E/L\) one then has
\(\bar A^2\bar v=0\) and \(\bar A\bar v\ne0\).
\end{corollary}
\begin{proof}
Under \eqref{obs:local}, Theorem~\ref{obs:joint} gives joint
invariance of \(H\), which contains \(d\), so \(L\subseteq H\).
Every nonempty product in \(\Gamma\) ends in \(A\), and \(Ax=d\).
Thus each generator of \(H\) lies in \(L\), giving
\(L=H\subseteq\ker u\). Conversely, if \(L\subseteq\ker u\),
then \(u\) kills every binary product applied to \(d\), which gives
the required equations. On the quotient, \(d\in L\) vanishes
and \(ux\ne0\) keeps \(x\) outside \(L\).
\end{proof}

Starting with \(\langle d\rangle\), replace a subspace \(Z\) by
\(Z+AZ+BZ\) until its dimension stops increasing.  This computes \(L\)
and gives a finite test for the infinite family of zeros.  In
particular an irreducible pair in this nullity range requires
\(A^2v=0\).  The extension of the zeros to words containing \(BBB\)
comes from the representation.  The carry calculation alone gives
only \(\tau>6\) on those words.  Also, the quotient need not respect
other letters or the temporal map \(F\).

\begin{proposition}\label{obs:sharp}
The bounds of five on dimension and three on nullity in the
failure case of Theorem~\ref{obs:joint} are sharp for
\eqref{obs:local}.  In dimension five, failure forces at least one
of \(uB^3d,\ uAB^3d\) to be nonzero.
\end{proposition}
\begin{proof}
In the failure case with \(\dim E=5\) the dimension bounds give
\(\dim D=1\).  If \(d=0\), every block in
\(\Gamma\) would kill \(x\), giving \(H=0\) and hence joint
invariance. Thus \(d\ne0\), and \(D=\langle d\rangle\).  A basis is
\(v,x,d,Bd,B^2d\).  Write \(B^3d=a v+b x+h\) with \(h\in H\).
The two coefficients cannot both vanish, and
\[
 uB^3d=b\,ux,\qquad uAB^3d=a\,ux .
\]

For the converse construction take basis \(v,x,d,d_1,d_2\).
Let \(A\) send \(v\) to \(x\) and \(x\) to \(d\), killing the
remaining basis vectors.  Let \(B\) kill \(v,x\) and act by
\(d\mapsto d_1\mapsto d_2\mapsto x\), with the last image optionally
replaced by \(v\).  Take \(\ell\) to select the \(d\) coordinate,
so \(u=\ell A\) selects \(x\).  Now \(H=\langle d,d_1,d_2\rangle\).
All three blocks preserve it and send \(x\) into it, whereas \(B\)
takes \(d_2\) outside.  Both choices satisfy \eqref{obs:local}.
\end{proof}

\section{Two commutators in the same product}

The insertion argument uses a single orbit row. The comparisons
below combine products from different rows and therefore require a
\emph{fixed} nonvanishing representation on \(S_1\).
Let \(\mathcal C\) be the two-sided ideal generated by the commutators
in the unital algebra of the nineteen ordinary matrices on \(E\).
Put \(N=\{z:\mathcal C z=0\}\).  Both \(N\) and \(\mathcal C E\)
are invariant under the algebra by the ideal property.

For a short example, \(w_{10}=(2,15,3,2,19)\).  Swapping the last
two ordinary letters, the first two, or both gives delays \(3,1,1\).
Expanding the product with \([P,Q]=PQ-QP\) gives
\[
 \ell[M_2,M_{15}][M_3,M_2]b_{19}=f(w_{10})\ne0 .
\]
The matrix \(M_2\) from the binary insertions appears in both factors.

\begin{proposition}\label{obs:commutators}
A fixed nonvanishing representation of a certificate through
196 on \(S_1\) satisfies
\[
 \dim\bigl(\mathcal C E/(\mathcal C E\cap N)\bigr)\ge3 .
\]
\end{proposition}

\begin{proof}
Use the following cuts, with the end symbol included on the right.
For each row \(i\), concatenating \(L_i R_i\) gives the orbit word
at the stated time. In the first row \(L_1R'_1\) is the word
obtained by the time-19 exchange \cite[\chronentry{2}]{daily}.
\[
\begin{array}{ccllll}
\toprule
 i&t& L_i&L'_i&R_i&R'_i\\
\midrule
 1&19&6,10,4&6,4,10&4,6,22&6,4,22\\
 2&11&5,10&10,5&7,4,19&4,7,19\\
 3&29&13,9,10,2&10,2,13,9&4,14,14,25&14,4,14,25\\
\bottomrule
\end{array}
\]
Set \(p_i=\ell(M_{L_i}-M_{L'_i})\).  Write \(q_j\) for the
difference of the right columns, including their common end column.
Permuted products agree modulo \(\mathcal C\), so \(p_i\) kills
\(N\) and \(q_j\in\mathcal C E\).

Here are the first free times of the controls, obtained by
\eqref{obs:carry}.  In each cell the order is \(L_iR_j,L_iR'_j,
L'_iR_j,L'_iR'_j\), omitting the orbit word on the diagonal.
\[
\begin{array}{c|ccc}
 i\backslash j&1&2&3\\ \hline
 1&(12,3,5)&(26,12,6,5)&(3,15,3,3)\\
 2&& (6,7,3)&(2,3,3,3)\\
 3&&& (1,31,1)
\end{array}
\]
Thus \(p_iq_j\) is zero above the diagonal and equals
\(f(L_iR_i)\ne0\) on the diagonal. If a linear combination of
the \(q_j\) belongs to \(N\), applying the \(p_i\) gives a triangular
system with zero right side and nonzero diagonal. All three
coefficients must vanish.
\end{proof}

A block upper triangular algebra with commuting diagonal actions
has strictly block upper triangular commutators.  Two levels would
give \(\mathcal C^2=0\), contradicting the preceding examples.
With more levels, a product of two commutators can act nontrivially.
A sign condition on the individual terms gives a further obstruction.

\section{Four levels with nonnegative contributions}

Take a real representation \eqref{obs:matrix} with \(k+1\) levels
numbered \(0,\ldots,k\), of arbitrary finite dimensions.  Suppose
the letter matrices are block upper triangular and, separately on
each level, their diagonal blocks commute.  The row spaces supported
on levels \(j,\ldots,k\) form an invariant flag.

Expanding by block multiplication gives one scalar term for each
nondecreasing sequence of levels \(i_0,\ldots,i_m\),
\[
 \ell_{i_0}
 (M_{s_0})_{i_0 i_1}\cdots
 (M_{s_{m-1}})_{i_{m-1}i_m}(b_e)_{i_m}.
\]
In this section assume each such term is nonnegative on legal words.
Entrywise nonnegative matrices and boundaries suffice.  The decision
is \(f(w)>0\).

\begin{lemma}\label{obs:marks}
Every positive word admits a set of at most \(k\) marked ordinary
positions such that every legal permutation within the intervening
gaps, fixing the marks and end, is also positive.
\end{lemma}
\begin{proof}
Choose a strictly positive term and mark exactly the positions at
which the level increases.  Within each gap, including the initial
and final gaps, the product uses commuting diagonal blocks on a
single level.  Each permutation retains the chosen scalar term, and
the remaining terms cannot cancel it.
\end{proof}

For words \(w,z\) with the same end and ordinary histogram, let
\(I(w,z)\) contain precisely the positions \(i\) at which both the
letters and the histograms strictly before \(i\) agree. A permutation
within the gaps leaves every mark in \(I(w,z)\). Conversely, if all
marks lie in \(I(w,z)\), subtracting consecutive prefix histograms
and removing the intervening marked letter gives identical gap
histograms. The last gap follows from the total histogram. Thus the
permitted permutations take \(w\) to \(z\) exactly when every mark
lies in \(I(w,z)\).

\begin{theorem}\label{obs:flags}
No certificate through 196 on \(S_{10}\) has a representation of
this form with at most four levels.  The data of the representation
may be chosen separately for each time, length, end and ordinary
histogram.
\end{theorem}

\begin{proof}
For a fixed orbit word \(w\) with \(m\ge k\) ordinary positions,
it suffices to cover all \(k\)-subsets by the sets \(I(w,z)\) of
eventually free controls \(z\) in the specified domain.  Any smaller
set can be extended to \(k\) marks.  Lemma~\ref{obs:marks} would
force at least one control to be positive, contrary to
\eqref{obs:propagate}.  All comparisons within a cover use identical
representation data under the allowed dependence.

The three covers have the following sizes. Only the last row
is needed here. The first two will locate the failures of the
explicit construction in Section~\ref{obs:candidate}.
\[
\begin{array}{rrrrrr}
\toprule
 t&m& k&\binom{m}{k}&\text{Controls}&\text{Range of }\tau\\
\midrule
 38& 9&2&36 & 5&2\text{ to }9\\
 61&15&3&455&35&5\text{ to }25\\
 79&19&3&969&93&10\text{ to }25\\
\bottomrule
\end{array}
\]

At time 79 a positive term can mark at most three of the 19
ordinary positions. As reported in \cite[\chronentry{13}]{daily},
the 93 controls listed in Appendix~\ref{app:covers} cover
all \(\binom{19}{3}=969\) triples. Each has delay between
10 and 25, so it belongs to \(S_{10}\) and must be rejected.
Whichever term is positive on \(w_{79}\), at least one of the
controls preserves it. This contradicts rejection.
\end{proof}

\begin{remark}\label{obs:cancel}
With signed level contributions, let \(P(w)\) be the sum of the
positive terms and \(N(w)\) the sum of the magnitudes of negative
terms.  For each positive term of \(w_{79}\), some control retains
that same term with the same sequence of levels.  Summing over the
93 controls and using their required nonpositive scores gives
\[
 \sum_z N(z)\ \ge\ \sum_z P(z)\ \ge\ P(w_{79})\ \ge\ f(w_{79})>0.
\]
At least one control requires negative mass at least \(f(w_{79})/93\).
Signed representations satisfying this cancellation bound remain
possible under the test.
\end{remark}

\section{An explicit candidate and its loss of positivity}\label{obs:candidate}

To see how the obstruction enters a construction, consider a matrix
whose level \(j\) records \(j\) marked sums and the histograms of
their \(j+1\) gaps, clipping each individual count at four.  From
an empty initial gap, each letter either increments its count in
the current gap or, if \(j<k\), becomes a mark and starts a new
empty gap.  Each choice has weight one.  The diagonal actions commute
and every letter matrix is singular, since at the last level counts
three and four of that letter have identical images when the other
coordinates agree.

Let \(\mathcal R_k(w)\) be the set of attainable records including
the end. The boundary columns must give score zero to every word
with delay below 26 and to one additional word
\[
 z_*=(4,6,12,4,8,6,9,9,6,3,19).
\]
This is the first substitute in the proof of
Theorem~\ref{obs:threshold}. Its exclusion distinguishes two
orderings at time 40 without assuming that \(z_*\) terminates. Put
\[
 Z_k=\mathcal R_k(z_*)\ \cup\
       \bigcup_{\tau(z)<26}\mathcal R_k(z).
\]
The end column selects all records outside \(Z_k\) with weight one.
This retains every coordinate permitted by the imposed zeros for
a nonnegative end column, since a positive weight on any record in
\(Z_k\) would accept a word required to have score zero.  Theorem~\ref{obs:binary} includes the entire infinite insertion family among
these imposed zeros.

For \(k=3\) the candidate is positive on \(w_0,\ldots,w_{60}\)
and first fails at time 61 \cite[\chronentry{13}]{daily}.
Appendix~\ref{app:marks} gives one choice of marks for each of the
first 61 words.
Every chosen record has all gap counts below four. Its legal
representatives are therefore the legal permutations within its
gaps. Enumerating distinct permutations in each gap and taking the
Cartesian product gives 142 representatives over times 0 through 37
and 1,236 over times 38 through 60, counting each time separately.
For each representative the first 26 input rows are nonfree, and
none of the chosen records occurs in \(z_*\). This proves positivity
without examining any saturated coordinate.  For
example, at time 40 the actual ordinary sums are
\((4,6,12,4,8,9,6,6,9,3)\) and the chosen marks are \(2,5,8\).
The second mark already separates the word from \(z_*\).

At time 61 the 35 controls in Appendix~\ref{app:covers} force
every record of the actual word
into \(Z_3\), since preserving exact gap histograms preserves their
clipped values as well.  Thus this score fails the implication from
time 60 to time 61.  With two marks the same argument gives positivity
through time 37 and failure at time 38.  The horizon 26 and the
extra excluded word belong only to this example.  Theorem~\ref{obs:flags} applies independently of those choices.

\section{Scope and verification}

The distinction between the first two rows of the table is whether the
test must accept every nonfree predecessor of an accepted word. Both
bounds concern the number of coordinates passed along a word. The
dimension five in Proposition~\ref{obs:sharp} concerns only the local
equations at one cut of \(w_{13}\).

\begin{center}
\small
\renewcommand{\arraystretch}{1.22}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.44\linewidth}>{\raggedright\arraybackslash}p{.52\linewidth}@{}}
\toprule
\textbf{Assumptions on the test} & \textbf{Consequence through 196}\\
\midrule
Nonvanishing on raw sums with \(\,J\subseteq B(J)\) &
At least 30 spatial coordinates are necessary.\\
The same test with \(J=B(J)\) &
At least 42 are necessary. This bound also applies to the fixed indicator in Theorem~\ref{obs:equivalence}.\\
Additive score on events with the three-input test in \eqref{obs:maskedrule} &
Twelve inequalities imply \(2H(196)\le0\).\\
Threshold with fixed pair weights on \(S_{10}\) &
Two contexts force opposite signs for \(c_{XY}-c_{YX}\).\\
Decision on \(\pi_k\bmod q\) on \(S_{14}\) &
For any fixed \(k,q\), a terminating substitute has the same residues.\\
Fixed nonvanishing product on \(S_1\) &
Two commutators must act nontrivially in one product.\\
At most four levels on \(S_{10}\) under Theorem~\ref{obs:flags} &
Every positive path on \(w_{79}\) persists in at least one terminating control.\\
\bottomrule
\end{tabular}
\end{center}

A positive threshold can reject a word by assigning it a negative
value. A nonvanishing test must assign it zero. In particular, the
dimension bounds in the first two rows do not follow for arbitrary
signed thresholds. Whether a regular language \(J=B(J)\) can contain
\(w_0\) remains open.

Appendix~\ref{app:cuts} gives the two Hankel minors and
Appendix~\ref{app:carry} the carry data for the insertion at time 14.
Appendix~\ref{app:covers} gives the controls used in
Theorem~\ref{obs:flags} and Remark~\ref{obs:cancel}, together with
an independent way to construct covers. Appendix~\ref{app:marks}
lists the marks used in Section~\ref{obs:candidate}.

\paragraph{AI assistance.} GPT-6.3 Astra helped develop the mathematical arguments and verification programs and drafted most of the text.

\clearpage
\appendix
\section{Cuts and carry data}\label{app:cuts}

\subsection{Cuts for the two Hankel minors}

Each entry specifies a prefix and a suffix for
Theorem~\ref{obs:minor-bound}. Read each row from left to right
and the rows from top to bottom. A cut after \(k\) ordinary sums
puts the first \(k\) sums in the prefix and the end symbol in the
suffix.

\paragraph{Forward propagation.}
A pair \((t,k)\) specifies the cut of \(w_t\) after \(k\) sums.
\[
\begin{array}{cccccc}
(36,1)&(11,1)&(19,1)&(9,1)&(12,2)&(19,2)\\
(20,2)&(8,1)&(0,1)&(8,2)&(23,4)&(1,1)\\
(4,1)&(14,2)&(9,2)&(9,3)&(10,2)&(6,1)\\
(14,3)&(15,3)&(5,1)&(11,3)&(16,3)&(4,2)\\
(7,2)&(12,4)&(29,6)&(5,2)&(16,4)&(35,8)\\
\end{array}
\]

\paragraph{Preimage equality.}
A quadruple \((n,t,h,k)\) specifies the cut of \(w(n)\) after
\(k\) sums. Its first \(h\) inputs are nonfree and \(F^h w(n)=w_t\).
{\small
\[
\begin{array}{@{}ccc@{}}
(111546634100,21,2,1)&(70546464406,20,0,2)&(7711177,11,1,1)\\
(1791961,9,3,1)&(8725654267,21,3,1)&(3468632,9,2,1)\\
(5837275,9,1,1)&(2630251,11,3,1)&(26752,4,0,1)\\
(227574622,14,0,2)&(897505798,17,1,1)&(94939,8,2,1)\\
(60398305,13,1,2)&(3763,2,0,1)&(7436,3,0,1)\\
(17720302760,21,4,3)&(4160513,11,2,1)&(5837275,9,1,2)\\
(65844745,13,1,3)&(52514,5,0,1)&(2630251,11,3,2)\\
(2572741,13,5,2)&(2777671,13,5,2)&(227574622,14,0,3)\\
(4160513,11,2,2)&(3493832,9,2,2)&(454050344,15,0,3)\\
(14655530,9,0,2)&(8202112027,19,1,2)&(7711177,11,1,2)\\
(17720302760,21,4,5)&(5837275,9,1,3)&(14655530,9,0,3)\\
(2937006391,17,1,4)&(893100298,17,1,3)&(2572741,13,5,3)\\
(4873103783,17,0,4)&(897505798,17,1,4)&(4545443,13,4,3)\\
(292192,7,1,2)&(7311127,11,1,3)&(19422481,13,3,4)\\
\end{array}
\]
}

\paragraph{Verification.}
Form \(w_0,\ldots,w_{36}\) by
\eqref{obs:carry}. For each quadruple initialize \(z=w(n)\), check
that \(z\) is nonfree before each of \(h\) replacements \(z\gets Fz\),
and check \(z=w_t\) at the end. For each list and each \(i<j\)
initialize \(z=u_iv_j\). Test for freeness before replacing \(z\)
by \(Fz\), stopping at the first success or after testing time 47.
Every crossing reaches a free row within this limit.

\newpage
\subsection{The insertion at time 14}\label{app:carry}

For \(z_{11}\) in Lemma~\ref{obs:loop}, take the cut before
pair 9, counting from zero. Column \(j\) describes \(F^jz_{11}\).
The maximum includes any central sum, \(g\) is the growth bit,
\(a=c_9=c_{L-9}\), \(h=h_9\) and \(s\) is the sum inserted at
that cut.
\[
\begin{array}{c|rrrrrrr|rrrrrrr}
\toprule
 j&0&1&2&3&4&5&6&7&8&9&10&11&12&13\\
\midrule
 \max p&14&10&17&11&18&16&15&13&15&16&15&18&17&16\\
 g&0&0&1&0&1&0&1&0&1&0&0&1&0&1\\
 a&0&1&0&0&0&1&1&1&0&0&0&1&1&1\\
 h&0&0&2&0&8&0&5&0&2&0&0&7&0&1\\
 s&5&10&2&4&8&16&14&10&2&4&8&16&14&10\\
\bottomrule
\end{array}
\]
The inserted sum starts at 5. Each column emits the sum in
the next column, and the last emits 2. At time 14 the original
row has maximum sum 9.

\section{Controls for the marked positions}\label{app:covers}

The lists below verify the three covers used in
Theorem~\ref{obs:flags} and Section~\ref{obs:candidate}. The set
\(I(w,z)\) records the positions where the letters agree and
the preceding prefixes have the same histogram.

\subsection{The five controls at time 38}

The word \(w_{38}\) has ordinary part
\((6,11,9,6,16,2,10,7,1)\) and end 25.  The five controls have
the same end.  Each pair of indices from 0 to 8 occurs together
in at least one set in the last column.
\[
\begin{array}{cll}
\toprule
\tau&\text{Ordinary sums of }z&I(w_{38},z)\\
\midrule
2&6,11,9,16,6,2,10,7,1&0,1,2,5,6,7,8\\
7&6,11,9,6,2,16,10,1,7&0,1,2,3,6\\
9&9,6,11,6,16,2,10,7,1&3,4,5,6,7,8\\
2&6,11,6,9,16,2,10,7,1&0,1,4,5,6,7,8\\
7&11,6,9,6,16,7,1,2,10&2,3,4\\
\bottomrule
\end{array}
\]

\subsection{Permutation ranks at times 61 and 79}

The ordinary parts of \(w_{61}\) and
\(w_{79}\), each followed by end 19, are respectively
\[
\begin{aligned}
 &(8,10,5,11,8,1,10,10,6,13,9,6,10,13,11),\\
 &(6,10,11,12,12,17,9,2,10,16,14,9,10,7,2,9,8,1,2).
\end{aligned}
\]
Every sum is positive, so every permutation is legal. Order the
distinct permutations of each multiset lexicographically, using the
numerical order on sums and assigning rank zero to the first word.
Each integer in the next two tables specifies one permutation of
the indicated row. Append 19 to recover the control.

To recover a word of rank \(r\), let \(n_s\) count the remaining
copies of sum \(s\), and put \(N=\sum_s n_s\). Among the
\(D=N!/\prod_s n_s!\) possible suffixes, precisely \(Dn_s/N\)
start with \(s\). In increasing order of the available \(s\), skip
a block of size \(Dn_s/N\) whenever \(r\) is at least that size,
subtracting the size from \(r\). At the first block that is not
skipped, append \(s\), decrease \(n_s\) by one and repeat with
the residual rank until \(N=0\). The initial values of \(D\) are
\(3405402000\) and \(281585880576000\), respectively.

For example, at time 79 the first listed rank, \(68365150171744\),
gives the ordinary sums
\[
 (6,10,11,9,12,12,17,2,14,9,16,10,10,7,1,2,9,2,8).
\]
The first free input occurs at time 20 relative to this control.
Its matching positions are \(0,1,2,7,12,13\), accounting for
\(\binom63=20\) triples before removing overlaps.

\begin{center}
\small
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.04}
\begin{tabular}{@{}rrrrr@{}}
\toprule
\multicolumn{5}{@{}l}{\textbf{Time 61.} Ranks of the 35 controls}\\
\midrule
1115711828 & 284527567 & 399207240 & 1119406056 & 1119370868\\
407186736 & 2771048065 & 1119795054 & 1115710491 & 1119338401\\
284527802 & 1119787202 & 346858104 & 1120346647 & 407113204\\
1701914144 & 1264502184 & 965594947 & 1119794161 & 1861171232\\
295262974 & 1119793502 & 1119794173 & 1119794424 & 1113142237\\
2547652261 & 1112702427 & 294864565 & 4381914 & 66576151\\
137340265 & 234299185 & 284043787 & 407115481 & 1113171445\\
\bottomrule
\end{tabular}
\end{center}

\begin{center}
\small
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.04}
\begin{tabular}{@{}rrrr@{}}
\toprule
\multicolumn{4}{@{}l}{\textbf{Time 79.} Ranks of the 93 controls}\\
\midrule
68365150171744 & 68433539244715 & 69708070733941 & 160059278524140\\
159795923008510 & 68393517292620 & 69711715399862 & 196607562691500\\
196616101439340 & 71313048069214 & 68407226422521 & 68648346233281\\
68404015458674 & 68404015506748 & 68404015511768 & 68649203457920\\
68404049188920 & 68363167299481 & 159707914228666 & 204423342257884\\
230994599902475 & 160041112970759 & 204655814393793 & 184178602757396\\
68667393190895 & 68721720550387 & 69715175945351 & 68403637063088\\
69711144239161 & 69711725255715 & 68652703632007 & 68652701088907\\
179673532515361 & 196507706564975 & 68433547855960 & 68433544851473\\
68433531603802 & 68433530582874 & 68365888220735 & 183887626453879\\
68667394116022 & 184178601532666 & 68431013426446 & 68404038723334\\
159825419234735 & 68407374248284 & 201581646143048 & 69123707837776\\
196507694423455 & 66150106654989 & 68404075353234 & 68365887555694\\
159705060532739 & 66164118404430 & 203823609394868 & 202727281427766\\
201592146440036 & 183891495063420 & 68433542747260 & 196606648886897\\
204423342184564 & 66164117851318 & 68648826098221 & 68404053566638\\
68404056317848 & 196496234936672 & 68667394063006 & 68311974882775\\
225327050292812 & 202727280034315 & 68325355220232 & 159705051013334\\
181764099263488 & 65737308014788 & 66653544079408 & 68312373644192\\
68311984409696 & 159791566445519 & 68310322919771 & 67021823033435\\
202728195622498 & 23247473466268 & 159784358912515 & 207260116080478\\
196507697712606 & 68403028505734 & 23309943349063 & 68404041216018\\
67025973569867 & 68433533215552 & 23212766715874 & 23209905929974\\
23212845532570 &  &  & \\
\bottomrule
\end{tabular}
\end{center}

\paragraph{Checking coverage.}
To verify the covers, initialize \(P\) with all \(k\)-subsets of
\(\{0,\ldots,m-1\}\). For each control \(z\), apply
\eqref{obs:carry} until the first free row, testing times 0 through
25 inclusive. Check that the first free time lies in the indicated
range. In the original pair \(w_t,z\), scan the ordinary letters
with two initially zero count vectors. Before increasing either
count, record a position if both the vectors and the current
letters agree. Delete from \(P\) every \(k\)-subset of the recorded
positions.

For the 35 and 93 controls the first free times sum to 456 and
1556, respectively. The matching sets yield 1594 and 3307 triples
with multiplicity, covering all 455 and 969 distinct triples.
In each case, including the five controls at time 38, \(P\) ends
empty. All 93 controls at time 79 lie in \(S_{10}\).

\subsection{Reproducing the covers without a list of controls}
\label{obs:replay}

The following recurrence constructs different covers at times 61
and 79 without using the two rank tables.

At time \(t=61\) take \(h=5\), and at \(t=79\) take \(h=10\).
Start each run with \(w=w_t\), \(m\) its number of ordinary sums,
\(r=1\) and \(P\) the set of all increasing triples of indices from
0 to \(m-1\). Repeat until \(P\) is empty.
\begin{enumerate}
\item Take the lexicographically first triple in \(P\).
Place \(-1\) before it and \(m\) after it to obtain five boundaries.
\item Start a trial with \(z=w\). For each pair of consecutive
boundaries \(a,b\), from left to right, visit
\(i=b-1,b-2,\ldots,a+2\), skipping the loop if \(b-1<a+2\).
At each visit use
\[
 r\gets 16807r\bmod 2147483647,\qquad
 j\gets a+1+(r\bmod(i-a))
\]
and exchange the entries of \(z\) at \(i,j\). Retain \(r\)
between trials and between triples.
\item Find the first free input among \(z,Fz,\ldots,F^{25}z\).
If there is none or its index is less than \(h\), repeat step 2
with the same boundaries. Stop the check with a failure if 50,000
trials for one triple give no control.
\item Otherwise retain \(z\) and remove from \(P\) every triple
contained in \(I(w,z)\). The chosen triple is among them since
each exchange stayed in one of its gaps.
\end{enumerate}

The ordinary parts of \(w_{61}\) and \(w_{79}\) have no zeros, so
every permutation is legal. The two runs give the following counts.
The maximum is the largest number of trials for one triple.
\[
\begin{array}{rrrrrr}
\toprule
t&\text{Trials}&\text{Maximum}&\text{Controls}&
   \text{Final }r&\text{Uncovered}\\
\midrule
61&18065&1788&47&2147331253&0\\
79&551440&19121&171&1314303317&0\\
\bottomrule
\end{array}
\]
These larger covers suffice for Theorem~\ref{obs:flags} and for the
failure at time 61. The bound in Remark~\ref{obs:cancel}
uses the smaller cover of 93 controls.

\section{Marks for the explicit construction}\label{app:marks}

For each time \(t\) from 0 through 60, the entry for \(w_t\)
specifies a record outside \(Z_3\) in Section~\ref{obs:candidate}.
Read the entries from left to right, starting at the first time
in each row. Each character denotes a single index, starting at
zero, with \texttt{A} and \texttt{B} denoting 10 and 11.
For example, the third entry in the row starting at 38 is
\texttt{258}, which marks positions \(2,5,8\) at time 40.
{\small
\[
\begin{array}{rl}
\toprule
\text{Times}&\text{Marks}\\
\midrule
0\text{ to }17&\texttt{0 0 01 01 01 01 01 01 01 02 02 02 02 02 02 02 02 13}\\
18\text{ to }37&\texttt{13 13 13 13 03 14 24 24 14 13 14 14 25 25 25 25 14 24 25 26}\\
38\text{ to }49&\texttt{246 136 258 258 258 136 147 258 258 258 258 148}\\
50\text{ to }60&\texttt{258 258 147 58B 269 25A 26A 37B 26A 38A 37A}\\
\bottomrule
\end{array}
\]
}

\end{document}